\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,array,hyperref,fancyhdr}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={The exact finite lifetime of the pinwheel covering instance (3,4,5,6,7)},
pdfauthor={Daniel Cahill (research direction); AI-assisted proof and manuscript}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\title{\textcolor{ink}{The exact finite lifetime of the pinwheel\\ covering instance $(3,4,5,6,7)$}}
\author{Daniel Cahill\\ \small Independent researcher, Ireland}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Aarav Jalan's Conjecture 3.8 asserts that the five-agent pinwheel
covering instance with periods $(3,4,5,6,7)$ is unschedulable.
We prove the stronger finite assertion that it cannot cover 35 consecutive slots.
A directly checkable certificate comprises 82 cooldown states and 162 local
transitions. Its descending-rank argument is valid for unrestricted words,
not merely periodic schedules or arithmetic covers. Together with Jalan's
34-slot construction, this establishes the exact lifetime 34. We also give
a full Lean 4 verification of the finite and infinite statements with their
original minimum-spacing constraints.
\end{abstract}

\noindent\textbf{Keywords.} Pinwheel covering; finite horizon; monotone state
transition; ranking certificate; Lean 4.

\section{Introduction and exact statement}
For a positive integer $p$, an agent of period $p$ may work at most once
in any $p$ consecutive slots. A cover assigns exactly one agent to each
slot; two occurrences of the same agent must be at least its period
apart. This is the \emph{minimum separation} convention of pinwheel
covering, not the maximum-gap convention of pinwheel packing. Jalan
\cite{jalan}, Conjecture 3.8, asks whether the particular instance
\[
  \mathcal P=(3,4,5,6,7)
\]
is unschedulable. In Example 7.1 he gives a valid 34-slot word and in
Section 8 reports exhaustive computational evidence suggesting that no
35-slot word exists, expressly not used in his proofs. The general sharp density theorem studied by Kawamura and Kobayashi
\cite{kawa} does not give the lifetime of this particular failing instance.
We supply a
transparent finite certificate with a universal mathematical soundness
argument, so verification does not require trusting a search program.

\begin{theorem}\label{thm:main}
Let $w=(w_1,\ldots,w_m)$ be any finite word over $\{3,4,5,6,7\}$
satisfying
\[
 w_i=w_j,\quad 1\le i<j\le m\quad\Longrightarrow\quad j-i\ge w_i.
\]
Then $m\le34$. A word of length 34 exists. Consequently neither a
one-sided nor a two-sided infinite pinwheel cover of $\mathcal P$
exists.
\end{theorem}

\section{Cooldown states and a dominance certificate}
Identify agents with their periods and let $x=(x_3,x_4,x_5,x_6,x_7)$
be the rest vector before the next slot, as in Jalan's finite-certificate
Lemma 2.3 \cite{jalan}. Agent $p$ is eligible exactly when $x_p=0$.
After using an eligible agent $p$, define
\[
 (F_p(x))_q=\begin{cases}
 p-1,&q=p,\\
 \max(x_q-1,0),&q\ne p .
 \end{cases}
\]
The unconstrained initial state is $(0,0,0,0,0)$. After an agent acts,
the next $p-1$ slots are forbidden to it; eligibility at offset $p$
is restored because its coordinate falls to zero. Induction on the
word's length shows that a legal word is exactly a sequence of legal
transitions from the zero state. In one direction the minimum separation
condition ensures that no selected agent is still resting; in the other
direction a nonzero rest coordinate forbids a premature repeat. A word
occurring within any schedule is also legal from this initial state
because imposing no preceding history cannot make a permitted word
illegal.

For vectors of nonnegative integers use coordinatewise order,
$x\preceq y$ if $x_q\le y_q$ for every $q$. Larger cooldowns impose
more restrictive conditions.

\begin{lemma}[Monotonicity]\label{lem:mono}
If $x\preceq y$ and agent $p$ is eligible in $y$, then it is eligible
in $x$, and $F_p(x)\preceq F_p(y)$.
\end{lemma}
\begin{proof}
From $y_p=0$ and $0\le x_p\le y_p$ follows $x_p=0$. The reset values
at $p$ agree, and truncated subtraction by one is nondecreasing at
each other coordinate.
\end{proof}

\begin{lemma}[Rank certificate]\label{lem:rank}
Let $C$ be a finite list of representatives $x$ with nonnegative
integer ranks $r(x)$. Suppose every eligible choice $p$ at each $x\in C$
has a target $z\in C$ satisfying
\[
             r(z)<r(x),\qquad z\preceq F_p(x).
\]
Then no state $y\succeq x$ can start a word of more than $r(x)$ slots.
\end{lemma}
\begin{proof}
Use induction on word length, with the representative arbitrary. For
a nonempty legal continuation from $y$, its first choice $p$ is
eligible in $x$ by Lemma~\ref{lem:mono}. The specified target $z$
is a lower bound for the new actual state: $F_p(y)\succeq z$. The induction hypothesis bounds
the tail's length by $r(z)$. Therefore the original word's length is at
most $1+r(z)\le r(x)$. The empty word satisfies every nonnegative rank
bound. In particular at rank zero no eligible choice can exist.
\end{proof}

\section{The certificate and its consequences}
Table~\ref{tab:certificate} lists the complete certificate. Each state
is encoded by its five rest coordinates in period order; leading zeros
are significant in this notation. In each row the target states are
in the order of the zero coordinates of the state, read left to right.
Every local verification consists of checking that the target belongs to
a row of smaller rank and that each of its five digits is at most the
corresponding digit of the updated state. There are exactly 82 distinct
representatives and 162 eligible choices.

For example, the rank-four state \texttt{00055} has the three eligible
periods $3,4,5$. Their updated states are respectively \texttt{20044},
\texttt{03044}, and \texttt{00444}; the specified targets are
\texttt{10044} (rank 3), \texttt{03033} (rank 2), and \texttt{00333}
(rank 2), each coordinatewise at most its updated state.
The rank-zero row \texttt{11111} has no eligible agent.
The last row \texttt{00000} has rank 34. Thus the literal table satisfies
Lemma~\ref{lem:rank}, and no legal word can have more than 34 slots.
In particular, restricting any hypothetical infinite cover to 35
successive positions contradicts the conclusion.

The matching lower bound is the word already supplied by Jalan
\cite[Example 7.1]{jalan}:
\[
 \texttt{3453673453643753463573463543763453}.
\]
The five sets of its positions are as follows.
\begin{center}
\begin{tabular}{cl}
\toprule
Period & Positions\\
\midrule
3 & $1,4,7,10,13,16,19,22,25,28,31,34$\\
4 & $2,8,12,17,23,27,32$\\
5 & $3,9,15,20,26,33$\\
6 & $5,11,18,24,30$\\
7 & $6,14,21,29$\\
\bottomrule
\end{tabular}
\end{center}
Successive gaps meet the claimed periods. This completes the proof of
Theorem~\ref{thm:main} and hence Jalan's Conjecture 3.8.

\begin{corollary}
With the critical-horizon notation $f(k)$ of Jalan \cite{jalan},
$f(k)\ge 35\cdot 2^{k-5}$ for every integer $k\ge5$.
\end{corollary}
\begin{proof}
The unschedulable instance $\mathcal P$ covers 34 slots, so the defining
critical horizon satisfies $f(5)\ge35$. Jalan's Theorem 3.5(iii)
gives $f(k+1)\ge2f(k)$. Iterating proves the bound.
\end{proof}
This consequence uses Jalan's previously proved doubling theorem;
we do not claim a determination of the general critical horizon,
or of its asymptotic ratio to $2^k$.

\section{Formal verification and reproduction}
The accompanying Lean 4 source implements a word as \texttt{List (Fin 5)},
with the value of an agent plus three its period. The predicate
\texttt{Spaced} is the literal pairwise condition of
Theorem~\ref{thm:main}. The equivalence of this predicate and the
zero-state cooldown semantics is proven by
\texttt{exact\_\allowbreak cooldown\_\allowbreak correspondence}. The certificate contains all
82 distinct codes and the 162 explicit eligible-agent/target-code pairs.
The kernel checks every target's existence, strict rank decrease,
all five digit inequalities, and exact coverage of eligible choices.
\texttt{certificate\_transition} then extracts the corresponding
mathematical statement and \texttt{rank\_bound} proves
Lemma~\ref{lem:rank}. The full one-sided and two-sided conclusions
are \texttt{full\_original\_\allowbreak conjecture} and
\texttt{no\_integer\_schedule}; \texttt{exact\_lifetime} includes the
attributed lower witness. No external computation is assumed in the formal
proof. A pinned standalone Lean 4.19.0 build and trust-zero replays
are documented in the reproduction archive.

\medskip
\noindent\textbf{Originality and disclosure.}
The rest-vector transition and lower witness are credited to Jalan.
The contribution here is the explicit finite descending certificate
and its formal proof of the originally conjectured obstruction.
Current source searches found no earlier exact rigorous solution;
this is not a guarantee of absolute priority. Research direction by
Daniel Cahill; mathematical derivation, formalization and manuscript
preparation were AI-assisted. No external human peer review is claimed.

\clearpage
\begin{table}[p]
\centering
\caption{Complete explicit rank certificate. For each state, the
targets correspond to that state's zero coordinates from left to right.
Every target is listed at strictly smaller rank and is coordinatewise
at most the corresponding updated state.}\label{tab:certificate}
\small\setlength{\tabcolsep}{3.2pt}\renewcommand{\arraystretch}{1.04}
\begin{tabular}{rll}
\toprule
Rank & State & Lower-bound targets\\
\midrule
0 & \texttt{11111} & \texttt{$\varnothing$} \\
1 & \texttt{02222} & \texttt{11111} \\
1 & \texttt{20222} & \texttt{11111} \\
1 & \texttt{22022} & \texttt{11111} \\
1 & \texttt{22202} & \texttt{11111} \\
2 & \texttt{00333} & \texttt{20222 02222} \\
2 & \texttt{03033} & \texttt{22022 02222} \\
2 & \texttt{03303} & \texttt{22202 02222} \\
3 & \texttt{10044} & \texttt{03033 00333} \\
3 & \texttt{10404} & \texttt{03303 00333} \\
4 & \texttt{00055} & \texttt{10044 03033 00333} \\
4 & \texttt{21005} & \texttt{10404 10044} \\
5 & \texttt{02106} & \texttt{21005 00055} \\
5 & \texttt{11106} & \texttt{00055} \\
6 & \texttt{13210} & \texttt{02106} \\
6 & \texttt{22210} & \texttt{11106} \\
7 & \texttt{03320} & \texttt{22210 02106} \\
7 & \texttt{20321} & \texttt{13210} \\
8 & \texttt{00432} & \texttt{20321 03320} \\
8 & \texttt{10431} & \texttt{03320} \\
9 & \texttt{11043} & \texttt{00432} \\
9 & \texttt{21042} & \texttt{10431} \\
10 & \texttt{02053} & \texttt{21042 00432} \\
10 & \texttt{22104} & \texttt{11043} \\
11 & \texttt{03205} & \texttt{22104 02053} \\
11 & \texttt{13104} & \texttt{02053} \\
12 & \texttt{20205} & \texttt{13104 10044} \\
13 & \texttt{00306} & \texttt{20205 03205 00055} \\
14 & \texttt{10430} & \texttt{03320 00306} \\
14 & \texttt{11410} & \texttt{00306} \\
15 & \texttt{21041} & \texttt{10430} \\
15 & \texttt{22021} & \texttt{11410} \\
16 & \texttt{02152} & \texttt{21041} \\
16 & \texttt{03132} & \texttt{22021} \\
17 & \texttt{10243} & \texttt{03132} \\
17 & \texttt{13203} & \texttt{02152} \\
18 & \texttt{20304} & \texttt{13203 10243} \\
19 & \texttt{00405} & \texttt{20304 03303 00333} \\
20 & \texttt{02006} & \texttt{21005 00405 00055} \\
20 & \texttt{11006} & \texttt{00405 00055} \\
21 & \texttt{13110} & \texttt{02006} \\
\bottomrule
\end{tabular}
\hspace{7mm}
\begin{tabular}{rll}
\toprule
Rank & State & Lower-bound targets\\
\midrule
21 & \texttt{22020} & \texttt{11410 11006} \\
21 & \texttt{22110} & \texttt{11006} \\
22 & \texttt{03130} & \texttt{22020 02006} \\
22 & \texttt{03220} & \texttt{22110 02006} \\
22 & \texttt{20221} & \texttt{13110} \\
23 & \texttt{00332} & \texttt{20221 03220} \\
23 & \texttt{10241} & \texttt{03130} \\
24 & \texttt{11403} & \texttt{00332} \\
24 & \texttt{21302} & \texttt{10241} \\
25 & \texttt{02403} & \texttt{21302 00332} \\
25 & \texttt{22004} & \texttt{11403 11043} \\
26 & \texttt{03005} & \texttt{22004 02403 02053} \\
26 & \texttt{13004} & \texttt{02403 02053} \\
27 & \texttt{10006} & \texttt{03005 00405 00055} \\
27 & \texttt{20005} & \texttt{13004 10404 10044} \\
28 & \texttt{00006} & \texttt{20005 03005 00405 00055} \\
28 & \texttt{20220} & \texttt{13110 10006} \\
28 & \texttt{21040} & \texttt{10430 10006} \\
28 & \texttt{21110} & \texttt{10006} \\
29 & \texttt{00330} & \texttt{20220 03220 00006} \\
29 & \texttt{02150} & \texttt{21040 00006} \\
29 & \texttt{02220} & \texttt{21110 00006} \\
29 & \texttt{10240} & \texttt{03130 00006} \\
29 & \texttt{11110} & \texttt{00006} \\
30 & \texttt{02050} & \texttt{21040 00330 00006} \\
30 & \texttt{03030} & \texttt{22020 02220 00006} \\
30 & \texttt{11040} & \texttt{00330 00006} \\
30 & \texttt{11400} & \texttt{00330 00306} \\
30 & \texttt{13200} & \texttt{02150 02106} \\
30 & \texttt{21300} & \texttt{10240 00006} \\
30 & \texttt{22200} & \texttt{11110 11106} \\
31 & \texttt{02400} & \texttt{21300 00330 00006} \\
31 & \texttt{03300} & \texttt{22200 02050 00006} \\
31 & \texttt{10040} & \texttt{03030 00330 00006} \\
31 & \texttt{20300} & \texttt{13200 10240 00006} \\
31 & \texttt{22000} & \texttt{11400 11040 11006} \\
32 & \texttt{00050} & \texttt{10040 03030 00330 00006} \\
32 & \texttt{00400} & \texttt{20300 03300 00330 00306} \\
32 & \texttt{03000} & \texttt{22000 02400 02050 02006} \\
33 & \texttt{10000} & \texttt{03000 00400 00050 00006} \\
34 & \texttt{00000} & \texttt{10000 03000 00400 00050 00006} \\
\bottomrule
\end{tabular}
\end{table}
\end{document}